\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Efficient Exact Routing in Large Cubic Graphs with Random-like Diameter},
 pdfauthor={Ethan M. Harper},pdfsubject={Cubic graphs, shortest-path routing, cyclic lifts}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\DeclareMathOperator{\diam}{diam}
\newcommand{\Z}{\mathbb Z}
\newcommand{\state}[3]{(#1\,|\,#2,#3)}
\newcommand{\dg}{\widehat d}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Efficient Exact Routing in Large Cubic Graphs\\[4pt] with Random-like Diameter\par}
\vspace{12pt}
{\large Ethan M. Harper\par}
\href{mailto:ethanmh5@illinois.edu}{\texttt{ethanmh5@illinois.edu}}
\end{center}
\begin{center}\small
\textit{Discovery credit.} The construction and the proof in this paper were discovered by\\ Anthropic's Claude Opus~5.6 with the assistance of OpenAI's GPT-6.3 Astra.
\end{center}

\begin{abstract}
A random cubic graph on $n$ vertices has diameter $\log_2 n+\log_2\log_2 n+O(1)$ with high probability, but its short paths are hard to find. We show that an algorithm which has no advance information about the graph, and learns its edges one at a time, needs $\Omega(\sqrt n)$ of them to connect two given vertices with constant probability. We then give a simple randomized construction, called SEBT2, of cubic graphs in which routing is easy. Two tokens take turns walking on a small random map that carries a clock with $m$ hours, and a vertex of the graph records the positions of the tokens and only the difference of their hours. Distances are given by an exact formula, a minimum of at most $2m+1$ sums of at most two table entries. If $m$ is about $n^{\delta}$ for a small constant $\delta>0$, the diameter is at most $\log_2 n+\log_2\log_2 n+O(1)$ with high probability. A vertex stores $n^{(1+\delta)/2+o(1)}$ bits. The source chooses a shortest path with $O(n^{\delta})$ table lookups, and every later hop takes a constant number. We also discuss resilience. With high probability every edge has a detour of length $O(\log\log n)$, and messages can be routed around broken edges without new tables.
\end{abstract}

\begingroup\small\tableofcontents\endgroup
\clearpage

\section{Introduction}\label{intro}

How should a message travel in a large sparse network? We would like the network to have few links at each vertex and a small diameter. We would also like every message to follow a shortest path, and every vertex on the way to forward it quickly, using little memory.

Random graphs achieve the first two goals. By the Moore bound, a cubic graph on $n$ vertices has diameter at least $\log n-O(1)$~\cite{MS}. Bollob\'as and Fernandez de la Vega~\cite{BF} proved that a uniformly random cubic graph has diameter
\[
 \log n+\log\log n+O(1)
\]
with high probability; see also~\cite[Theorem~2.13]{Wor}. We call the diameter of a cubic graph \emph{random-like} if it is at most this large, that is, at most $\log n+\log\log n+O(1)$. This paper is about the other two goals. We first explain why they are difficult in a random graph, and then construct cubic graphs which achieve all four.

Throughout, $\log=\log_2$ and $\ln$ is the natural logarithm. \emph{With high probability} means with probability tending to one as $n\to\infty$.

\subsection{The trouble with routing in random regular graphs}\label{trouble}

\paragraph{Finding a path takes many probes.}
Suppose that we do not know the graph in advance. We are given two vertices $x$ and $y$, and we learn the edges by probing. A \emph{probe} names a vertex and one of its three ports. The answer is the neighbor behind this port. A probing algorithm may choose each probe depending on all earlier answers. It succeeds once the edges it has seen contain a path from $x$ to $y$. We call it \emph{local} if it only probes vertices that it has already reached from $x$, as a message traveling through the network would.

\begin{proposition}\label{probe}
Let $x\ne y$ be fixed vertices of a uniformly random simple labeled cubic graph on $n$ vertices, where $n$ is even, and let its ports be numbered at random. There is an absolute constant $C$ such that every probing algorithm succeeds within $q\ge1$ probes with probability at most $Cq^2/n$. A local algorithm succeeds within $q$ probes with probability at most $Cq/n$.
\end{proposition}
\begin{proof}
We may assume $q\le n/2$, since otherwise both bounds exceed one when $C\ge4$. Use the configuration model~\cite{Bol,Wor}. Give every vertex three numbered half-edges and pair all $3n$ half-edges uniformly at random. Every simple cubic graph with numbered ports arises equally often, and the result is simple with probability bounded below by a positive constant~\cite{Bol,Jan}. So it is enough to prove the two bounds for the random pairing. By averaging we may also assume that the algorithm is deterministic.

Let every probe reveal the partner of the probed half-edge. This tells the algorithm a little more than the neighbor. Given all earlier answers, this partner is uniformly distributed among the other unpaired half-edges. There are at least $3n-2q\ge2n$ of these. Consider the first probe after which $x$ and $y$ are connected in the revealed graph. Just before it, $x$ and $y$ lie in different components, and the new edge joins these two components. So the partner lies in the one which does not contain the probed half-edge. Fewer than $q$ edges have been revealed, so this component has at most $q$ vertices and at most $3q$ half-edges. Hence a given probe connects $x$ to $y$ with probability at most $3q/(2n)$. A probe that only repeats an earlier one never does. Sum over the $q$ probes. For a local algorithm the component of $y$ is the single vertex $y$, and the probability is at most $3/(2n)$ per probe.
\end{proof}

A shortest path has about $\log n$ edges. Yet a message which learns the graph only as it travels needs on the order of $n$ probes to have a constant chance of meeting its target. Even a search that may look anywhere needs on the order of $\sqrt n$. Bidirectional search~\cite{Nich} matches the second bound up to logarithmic factors. Angel, Benjamini, Ofek and Wieder~\cite{ABOW} proved tight bounds of this kind for the binomial random graph, and compared local algorithms with algorithms that may probe anywhere. Kleinberg~\cite{Kl} found the same phenomenon in small-world networks: if the long-range links are uniformly random, short paths exist but no decentralized algorithm finds them efficiently.

\paragraph{Tables are large.}
The alternative is to compute information about the graph in advance. Proposition~\ref{probe} does not apply to this case. If every vertex stores the next step towards every destination, routing is exact and immediate, but each vertex needs about $2n$ bits. For general graphs this cannot be improved by more than a constant factor. Gavoille and P\'erenn\`es~\cite{GP} showed that in some networks of maximum degree three, shortest-path routing requires $\Theta(n)$ bits at $\Theta(n)$ vertices. Buhrman, Hoepman and Vit\'anyi~\cite{BHV} showed that in most models of routing, almost all graphs on $n$ labeled vertices require $\Theta(n^2)$ bits in total. Here almost all graphs are dense. We do not know a corresponding lower bound for random cubic graphs, but we also know of no exact scheme for them with $o(n)$ bits per vertex.

\paragraph{Short tables give longer routes.}
One can save memory by giving up shortest paths, a trade-off first studied by Peleg and Upfal~\cite{PU}. The schemes of Thorup and Zwick~\cite{TZ} use about $\sqrt n$ bits per vertex up to logarithmic factors, and their routes are at most three times as long as necessary. But a factor of three is a high price for a graph that was chosen for its small diameter.

The difficulty is felt in practice as well. Jellyfish~\cite{Jelly} is a proposal to connect the switches of a data center by a random regular graph. Its authors name routing as one of the main challenges of such an unstructured network.

\subsection{Results}\label{results}

We use randomness in a different place. Instead of choosing a large graph at random, we choose a small random \emph{map} and build the large graph from it by a fixed rule. The map is known to every vertex in advance, and the rule is simple enough that distances in the large graph can be read off the map.

\begin{theorem}\label{main}
Fix a constant $0<\delta<1/8$. For every sufficiently large integer $N$ there is an order $n\le N$ with $n=(1-o(1))N$ and a randomized algorithm which constructs a graph $G$ on $n$ vertices with the following properties.
\begin{enumerate}
\item[(a)] $G$ is always simple, connected and cubic, and the routing described below always follows a shortest path.
\item[(b)] With high probability, $\diam G\le\log n+\log\log n+\log(1/\delta)+O(1)$. The constant in $O(1)$ does not depend on $\delta$.
\item[(c)] Every vertex stores at most $n^{(1+\delta)/2+o(1)}$ bits.
\item[(d)] The source of a message finds a shortest path with $O(n^{\delta})$ table lookups. It attaches $\delta\log n+O(1)$ bits to the message in addition to the destination. Every later hop takes a constant number of table lookups.
\item[(e)] The whole graph is described by $n^{(1-\delta)/2+o(1)}$ bits. From this description, a vertex computes its own tables in time $n^{(1+\delta)/2+o(1)}$.
\end{enumerate}
\end{theorem}

The coefficient of $\log\log n$ in (b) is the same as for random cubic graphs. Theorem~\ref{diam} gives a more general bound. It shows, for instance, that polylogarithmic routing time and $n^{1/2+o(1)}$ bits per vertex are possible if we allow the coefficient 2 instead of 1.

Exactness in (a) does not depend on chance or on the size of $n$. Only the bound on the diameter is probabilistic, and it is asymptotic. Section~\ref{certsec} shows how to bound the diameter of a given graph. Section~\ref{resilience} discusses what happens when edges or vertices are lost.

\subsection{The idea}

Two tokens stand on the map. One is awake and walks along the edges of the map. The other is asleep on one of several marked vertices, the \emph{gates}. When the awake token is on a gate it may fall asleep and wake the other. The vertices of the large graph are the states of this game, and the edges are the moves. To go from one state to another, each token has to reach its target. If nothing else is added, the distance is essentially a sum of two map distances. This makes routing easy. But the diameter then pays for two worst cases, one for each token, and the router has no choice that would avoid them.

SEBT2 adds a clock. The map consists of $m$ copies of the same trees, one copy for each \emph{hour}, and some of its edges lead from one hour to another. The crucial rule is that a state does not record the hours of the two tokens, but only their \emph{difference}. A destination in the large graph is therefore not a single pair of positions on the map. It is a family of $m$ pairs, one for each hour, and the router may choose the best of them. One good hour is enough. The distance becomes a minimum of about $2m$ sums of two map distances, still easy to compute, and the minimum is small even when most of its terms are large.

\subsection{Relation to earlier work}

\paragraph{Cubic graphs of small diameter.}
The degree-diameter problem is surveyed by Miller and \v{S}ir\'a\v{n}~\cite{MS}. Capalbo~\cite{Cap21} gave explicit cubic graphs of diameter $(1+o(1))\log n$. Two recent papers~\cite{Ha1,Ha2} construct cubic graphs deterministically whose diameter is strictly smaller than that of a random cubic graph of the same order. The graph of~\cite{Ha2} has a description of polylogarithmic length, and exact routing by bidirectional search takes about $\sqrt n$ time for each message, up to logarithmic factors. Here we do not improve on the diameter of random graphs. Instead we spend memory to save time. Every vertex stores about $n^{(1+\delta)/2}$ bits, and in return the work at the source drops to about $n^{\delta}$ and is constant at every later hop.

\paragraph{Lifts.}
Copying a graph once for each element of a group, with a shift on each edge, is the voltage graph construction of Gross~\cite{Gr} and Gross and Tucker~\cite{GT}. Our map is such a lift with cyclic shifts chosen at random. General random lifts use uniformly random permutations~\cite{AL}.

\paragraph{Token games.}
Without clocks and gates, moving tokens one at a time leads to wreath products of graphs, whose distances are known to be sums in the same way~\cite{CD}. The gates keep the degree at three. This principle is familiar from the cube-connected cycles~\cite{PV}, for which exact routing and the diameter are known~\cite{MC}, and from swapped networks~\cite{Pa,Xi}. SEBT2 grew out of SEBT1, an unpublished version of the game without clocks.

\paragraph{Random constructions.}
The proof of the diameter bound explores the map from four vertices at once. It follows the method of Bollob\'as and Fernandez de la Vega~\cite{BF}, which Bollob\'as and Chung~\cite{BC} applied to a cycle with a random matching.

\subsection{Organization and notation}

Section~\ref{construction} defines the graph. Section~\ref{routing} proves the distance formula and describes the router. Section~\ref{diameter} bounds the diameter and completes the proof of Theorem~\ref{main}. Section~\ref{resilience} discusses resilience to damage. The main symbols are collected here.

\begin{center}\small
\begin{tabular}{ll}
\hline
$K$, $t$ & number and height of the binary trees in the base\\
$m$ & number of hours on the clock, always even\\
$r_i$ & root of tree $i$, also called a gate\\
$M$ & the map, with $|M|=Km(2^{t+1}-1)$ vertices\\
$\state ixa$ & state: one token sleeps on $r_i$, the other is at $x$, its clock $a$ hours ahead\\
$d(x,y;z)$ & distance in $M$ from $x$ to $y$ when the clock advances by $z$ in total\\
$\dg(x,y;z)$ & the same for walks that visit a gate\\
$P$ & number of places at the leaves, $P=K2^{t+1}$\\
\hline
\end{tabular}
\end{center}

\section{The construction}\label{construction}

\subsection{The map}

Let $K\ge1$, $t\ge1$ and $m\ge2$ be integers with $m$ even. We think of $\Z_m$ as the hours on a clock.

\begin{quote}
\emph{Trees.} Take $K$ perfect binary trees of height $t$, numbered by $i$. Call the root $r_i$ of tree $i$ a gate. Give each leaf two free places.

\emph{Pairs.} Pair up all places uniformly at random. Orient each pair in some fixed way, and give it a shift in $\Z_m$. The shifts are independent and uniformly distributed.

\emph{Hours.} Take one copy $(x,a)$ of each tree vertex $x$ for every hour $a\in\Z_m$. Tree edges join copies in the same hour. A pair with shift $\sigma$, directed from a place at leaf $x$ to a place at leaf $y$, joins $(x,a)$ to $(y,a+\sigma)$ for every $a$.

\emph{Test.} If the resulting graph $M$ has a loop or a repeated edge or is not connected, start again with new random choices.
\end{quote}

The trees together with the pairs form the \emph{base}. The graph $M$ is the \emph{map}. Crossing a pair against its orientation changes the hour by $-\sigma$. The total change of the hour along a walk is called the \emph{shift} of the walk. In $M$ every gate $(r_i,a)$ has degree two and every other vertex has degree three. No two gates are adjacent.

The test rarely fails. Let $Q=K2^t$ be the number of leaves. The expected number of pairs that join a leaf to itself is $Q/(2Q-1)$. Such a pair does harm only if its shift is $0$ or $m/2$. The expected number of couples of pairs that join the same two distinct leaves is $Q(Q-1)/\bigl((2Q-1)(2Q-3)\bigr)$. They do harm only if their shifts agree when both are directed from the same leaf. So for large $Q$ the map has a loop or a repeated edge with probability at most $2/m$. Under the assumptions of Theorem~\ref{diam}, it is connected with high probability, as we show in Section~\ref{finish}.

\subsection{The graph}

\begin{quote}
\emph{States.} A state $\state ixa$ consists of a tree $i$, a tree vertex $x$ and an hour $a\in\Z_m$. The sleeping token is on the gate $r_i$. The awake token is at $x$, and its clock is $a$ hours ahead of the clock of the sleeping token.

\emph{Walk.} If $(x,a)$ and $(x',a')$ are adjacent in $M$, then $\state ixa$ is joined to $\state i{x'}{a'}$.

\emph{Pass.} For all trees $i$, $k$ and all hours $a$,
\[
 \state i{r_k}a\quad\text{is joined to}\quad\state k{r_i}{1-a}.
\]
\end{quote}

The vertices of $G$ are the states. In a pass the awake token falls asleep on $r_k$ and the other token wakes up on $r_i$. The difference of the clocks is now measured from the other token, which turns $a$ into $-a$. The additional $1$ ensures that a pass always changes the state.

\begin{proposition}\label{cubic}
$G$ is a simple connected cubic graph with $n=K|M|=K^2m(2^{t+1}-1)$ vertices.
\end{proposition}
\begin{proof}
Since $1-(1-a)=a$, the pass is its own inverse. It has no fixed point, because $2a=1$ has no solution in $\Z_m$ for even $m$. The walking edges form $K$ copies of $M$. A state in which the awake token is on a gate has two walking edges and one pass. Every other state has three walking edges. No pass coincides with a walking edge, because no two gates are adjacent in $M$. So $G$ is simple and cubic. To reach $\state jyb$ from any state, walk to some copy of $r_j$, pass, and walk to $y$ in hour $b$. This is possible because $M$ is connected.
\end{proof}

\section{Distances and routing}\label{routing}

\subsection{The distance formula}

The map looks the same from every hour. So the distance in $M$ from $(x,a)$ to $(y,a+z)$ does not depend on $a$. We denote it by $d(x,y;z)$. Let $\dg(x,y;z)$ be the length of a shortest walk from $(x,a)$ to $(y,a+z)$ that visits a gate. Reversing a walk gives $d(x,y;z)=d(y,x;-z)$.

\begin{theorem}\label{distance}
The distance in $G$ from $\state ixa$ to $\state jyb$ is the smallest of the following numbers, where $z$ runs over $\Z_m$.
\begin{align}
 \text{No pass, only if $i=j$:}\quad & d(x,y;\,b-a)\label{none}\\
 \text{One pass:}\quad & 1+d(x,r_j;\,z)+d(r_i,y;\,z+a+b-1)\label{one}\\
 \text{Two passes:}\quad & 2+d(r_i,r_j;\,z)+\dg(x,y;\,z+b-a)\label{two}
\end{align}
\end{theorem}
\begin{proof}
\emph{Lower bound.} Consider any route between the two states. Let $A$ be the token that is asleep at the start and $B$ the token that is awake. A token wakes up on the gate on which it fell asleep, and the map looks the same from every hour. Hence all steps of $A$ together form one walk in $M$, and so do all steps of $B$. Let $\alpha$ and $\beta$ be the shifts of these two walks.

Let $a'$ be the hour recorded in the current state. Put $u=a'$ while $B$ is awake and $u=1-a'$ while $A$ is awake. A step of $B$ with shift $\sigma$ increases $u$ by $\sigma$, and a step of $A$ with shift $\sigma$ decreases it by $\sigma$. A pass does not change $u$. Therefore $u$ changes by $\beta-\alpha$ along the route.

Suppose that the number of passes is odd. Then $B$ walks from $x$ to $r_j$ and $A$ walks from $r_i$ to $y$. At the end $u=1-b$, so $\alpha=\beta+a+b-1$. The route is at least as long as~\eqref{one} with $z=\beta$. Suppose that it is even and positive. Then $A$ walks from $r_i$ to $r_j$, while $B$ walks from $x$ to $y$ and falls asleep on a gate on the way. At the end $u=b$, so $\beta=\alpha+b-a$. The route is at least as long as~\eqref{two} with $z=\alpha$. Without a pass only $B$ moves, and we obtain~\eqref{none}.

\emph{Attainment.} This is clear for~\eqref{none}. For~\eqref{one}, walk from $x$ to $r_j$ with shift $z$, pass, and walk from $r_i$ to $y$ with shift $z+a+b-1$. The final hour is $1-(a+z)+(z+a+b-1)=b$. For~\eqref{two}, take a shortest walk for $\dg(x,y;\,z+b-a)$ and cut it at a gate. Follow the first part, pass, walk from $r_i$ to $r_j$ with shift $z$, pass again, and follow the second part. If the first part has shift $s$, the hour after the second pass is $1-(1-(a+s)+z)=a+s-z$. The second part adds $z+b-a-s$, and the final hour is $b$.
\end{proof}

\subsection{The router}

A message at $\state ixa$ with destination $\state jyb$ is forwarded as follows. To \emph{step along} $d(x,y;z)$ means to take the first step of a shortest walk from $x$ to $y$ with shift $z$, and similarly for $\dg$.

\begin{quote}
If the message has arrived, stop. Otherwise find the smallest number in Theorem~\ref{distance}.

\emph{No pass.} Step along $d(x,y;\,b-a)$.

\emph{One pass, with shift $z$.} If $x=r_j$ and $z=0$, pass. Otherwise step along $d(x,r_j;\,z)$.

\emph{Two passes, with shift $z$.} If $x$ is a gate, pass. Otherwise step along $\dg(x,y;\,z+b-a)$.
\end{quote}

Each hop lowers the distance by one, so the message follows a shortest path. There are two ways to organize the work.

\paragraph{The message carries only its destination.} Every vertex on the way compares at most $2m+1$ numbers, each a sum of at most two table entries and a constant.

\paragraph{The source decides.} Only the source compares these numbers. It adds a short note to the message, namely which of the three lines it chose and one hour.
\begin{itemize}
\item In the case of one pass, the note contains the hour $w=a+z$ at which the pass will take place. This does not change while the awake token walks. A vertex whose recorded hour is $a$ finds $z=w-a$.
\item In the case of two passes, the note contains $z$. At the first pass the line changes to \emph{one pass}, and the note becomes $w=a+z$, where $a$ is the hour just after the pass.
\item At the last pass the line changes to \emph{no pass}, and no hour is needed.
\end{itemize}
Every later hop now takes a constant number of table lookups. The note has $\lceil\log m\rceil+2$ bits.

\subsection{Memory}\label{memory}

The vertex $\state ixa$ needs three rows of numbers,
\[
 d(x,\cdot\,;\cdot),\qquad \dg(x,\cdot\,;\cdot),\qquad d(r_i,\cdot\,;\cdot),
\]
each with $|M|$ entries. An entry consists of a distance and the next step. Let $d_*$ be the largest value of $\dg$. This is also an upper bound for $d$. Then a vertex stores at most
\begin{equation}\label{bits}
 3\,|M|\,\bigl(\lceil\log(d_*+1)\rceil+2\bigr)\ \text{bits},\qquad |M|=\sqrt{nm(2^{t+1}-1)}.
\end{equation}
The rows are computed by breadth-first search. For $\dg$ we search two layers, each a copy of $M$. A step that enters a gate leads into the second layer, and a search that starts at a gate starts there. This takes $O(|M|)$ steps.

The value of $d_*$ is easy to bound. If every vertex of $M$ has distance at most $\rho_0$ from one particular gate, then $d_*\le2\rho_0$, since every walk may go through this gate. Hence $d_*<2|M|$ always, and an entry never needs more than $O(\log n)$ bits.

\section{The diameter}\label{diameter}

\begin{theorem}\label{diam}
Let $m$ be even, and suppose that
\begin{equation}\label{range}
 (\log n)^6\le m\le n^{1/8},\qquad 8\log n\le2^t\le32\log n,
\end{equation}
where $n=K^2m(2^{t+1}-1)$. Then with high probability
\[
 \diam G\le\log n+\log\log n+\log\frac{\log n}{\log m}+O(1),
\]
and $d_*\le3\log n+O(\log\log n)$.
\end{theorem}

If $m$ is about $n^\delta$ with a constant $\delta$, the third term is $\log(1/\delta)+o(1)$, and the diameter is random-like. If $m$ is a fixed power of $\log n$, the third term is at most $\log\log n$, and the coefficient of $\log\log n$ is 2. The proof shows that $O(1)$ can be replaced by 77 for large $n$. We made no attempt to lower this number.

We prove the bound for a single draw of the map, without the test of Section~\ref{construction}. We also show that a single draw passes the test with high probability. So the same statement holds for the map that is finally accepted.

\subsection{Why one pass is enough}

Here is a rough count. Fix two states and look for a route with one pass and length $S$. It consists of a walk of some length $R$ for one token and a walk of length about $S-R$ for the other. For each $R$ there are about $2^S$ such pairs of walks. A pair of walks is useful if both end at the right place and their shifts match. This has probability about
\[
 \frac1{P^2m}\approx\frac1{n\log n}.
\]
There are about $\log m$ useful values of $R$, because $R$ can move by this much before one of the walks becomes too short to reach its end at all. So we expect about $2^S\log m/(n\log n)$ routes. All pairs of states should have a route once this number is a large multiple of $\ln n$, that is, when $S$ is the bound of the theorem. To make this precise we draw the pairs first and the shifts afterwards. The pairs provide many walks, and the shifts are fresh randomness which makes these walks independent.

\subsection{Preparations}

Recall that $P=K2^{t+1}$ is the number of places. From $n=K^2m(2^{t+1}-1)$ and~\eqref{range} we get
\begin{equation}\label{sizes}
 16\,n\log n\le P^2m\le128\,n\log n,\qquad n^{7/16}\le P\le n,
\end{equation}
the last inequality for large $n$. In particular $m\le P^{2/7}$.

In this section, distances and walks refer to the base unless we say otherwise. A walk is \emph{nonbacktracking} if it never crosses an edge and immediately returns. The first lemma counts such walks.

\begin{lemma}\label{count}
Suppose that a nonbacktracking walk has just entered a leaf through a pair. Let $w_d$ be the number of ways to continue it by $d$ steps, without backtracking, so that the last step crosses a pair. If all trees met on the way are new, then
\[
 2^{d-3}\le w_d\le2^d\qquad(1\le d\le2^{t-2}).
\]
\end{lemma}
\begin{proof}
There are at most two choices at each step. For the lower bound, first imagine that the trees continue upwards forever, and write $w_d^*$ for the corresponding number. Then $w_1^*=w_2^*=1$. We claim that
\[
 w_d^*=w_{d-1}^*+2w_{d-2}^*\qquad(d\ge3).
\]
If the walk leaves at once through the other place at the same leaf, $w_{d-1}^*$ ways remain. Otherwise it climbs $k\ge1$ steps, descends $k$ steps and leaves. The first step down is forced, so this can be done in $2^{k-1}\cdot2=2^k$ ways, twice as many as for $k-1$. These walks contribute $2w_{d-2}^*$. By induction $w_d^*\ge2^{d-2}$.

The true trees only exclude walks that climb $t+1$ times in a row. Such a climb begins at one of at most $d$ times and fixes $t+1$ choices. So at most $d\,2^{d-t-1}\le2^{d-3}$ walks are excluded.
\end{proof}

Put $h=\lceil\frac12\log P\rceil$, and let $I$ be the set of all integers $R$ with
\begin{equation}\label{window}
 P\,m^{1/3}\le2^{R+h}\le P\,m^{2/3}.
\end{equation}
This is the range of useful walk lengths. Let $R\in I$. For large $n$ we have $R>h$. Also $2^R\le P^{1/2}m^{2/3}\le P^{1/2+4/21}$, which is smaller than $P^{3/4}$. The next lemma is the heart of the proof.

\begin{lemma}[Many links]\label{links}
There is an absolute constant $c>0$ for which the base has the following property with high probability. For all tree vertices $x,y$ and all trees $i,j$, whether or not some of them coincide, there are disjoint sets $A_R$ and $B_R$ $(R\in I)$ of pairs, called links, with
\[
 |A_R|,\,|B_R|\ge\lambda_R:=c\,\frac{2^{R+h}}P .
\]
For every link in $A_R$ there is a walk from $x$ to $r_j$ with at most $R+h+1$ steps which crosses this link once and crosses no other link. For every link in $B_R$ there is such a walk from $y$ to $r_i$.
\end{lemma}

\subsection{Exploring the base from four vertices}

We prove Lemma~\ref{links}. Fix $x,y,i,j$. The four \emph{sources} are $x$, $y$, $r_i$ and $r_j$. We treat them as four different roles even if some of them coincide.

We reveal the pairs one at a time. A tree is \emph{visited} if it contains a source or a place whose partner has been revealed. An \emph{exit} is a place in a visited tree whose partner is still unknown. To \emph{reveal} an exit means to reveal its partner. Whatever has happened before, this partner is uniformly distributed among the other places with unknown partners. If it lies in a new tree, we may walk on into this tree. Otherwise it is an exit as well. We call this a \emph{hit}. A hit uses up both exits, and we never walk on through it.

\paragraph{The start.}
The places in the trees of the sources are the \emph{starting places}. There are at most $4\cdot2^{t+1}$ of them. Every exit found later is reached from exactly one starting place, and its \emph{depth} is the number of steps from there on the walk that found it. Starting places have depth zero. If there are no hits, exactly $w_d$ exits of depth $d\ge1$ lie beyond each starting place. Indeed the first step crosses the pair at the starting place, and the step out of the exit completes one of the walks counted in Lemma~\ref{count}.

Put $f=\lfloor\frac16\log P\rfloor$ and reveal all exits of depth less than $f$. These are at most $2^{t+3+f}$ reveals. So at most $2^{t+4+f}$ trees are visited, which have at most $2^{2t+5+f}$ places, and each reveal is a hit with probability at most $2^{2t+6+f}/P$. Hence there are nine or more hits with probability at most
\[
 \left(2^{t+3+f}\cdot\frac{2^{2t+6+f}}P\right)^{9}\le\bigl(2^{3t+9}P^{-2/3}\bigr)^9=P^{-6+o(1)}.
\]
There are at most $P^4$ choices of the sources. So with high probability there are at most eight hits for every choice. A hit lies beyond at most two starting places, where a place also counts as lying beyond itself. Hence at most 16 starting places are \emph{spoiled} by a hit.

\paragraph{Private places.}
We now give each source some starting places of its own. Let $s$ be a source of height $k$ in its tree, where leaves have height zero. By climbing up to four steps and descending, we find at least $\min(2^{k+5},2^{t+1})$ places in this tree within distance $k+8$ of $s$. Go through the four sources in order of increasing height. Give $s$ exactly $\lceil2^{k-2}\rceil$ of these places which are not spoiled and have not been given away. This is possible because
\[
 16+4\lceil2^{k-2}\rceil\le\min(2^{k+5},2^{t+1}).
\]
An exit of depth $d$ beyond a private place of $s$ \emph{belongs} to $s$, and we call $k+8+d$ its \emph{radius}. So the distance from $s$ to an exit is at most the radius of the exit. For the gates $r_i$ and $r_j$ we only need exits of radius at most $h$. Those of larger radius belong to nobody. They are never revealed in their own right, but they stay in the random pairing, and a partner there is a hit like any other.

We shall treat the exits in order of increasing radius. Let $C_s(R)$ be the set of exits of radius $R$ that belong to $s$ at the moment when radius $R$ has its turn. Its size is at most $2^k\cdot2^{R-k-8}\le2^R$. Now let $R\in I$ if $s$ is $x$ or $y$, and let $R=h$ if $s$ is one of the two gates. If there were no more hits, Lemma~\ref{count} would also give a lower bound, and we would have
\begin{equation}\label{crowd}
 2c_1\,2^R\le|C_s(R)|\le2^R,\qquad c_1=2^{-14}.
\end{equation}
Indeed the number would be at least $2^{k-2}\cdot2^{(R-k-8)-3}$. The lemma applies with $d=R-k-8$, since $d\ge1$ for large $n$ and $R\le\log n\le2^{t-3}$.

\paragraph{Growth.}
Exits of depth less than $f$ have been revealed, so all radii are now at least $f+8$. Reveal the sets $C_s(R)$ in order of increasing $R$. Do this for all four sources up to radius $h-1$, and then for $x$ and $y$ only, up to the largest radius in $I$. Skip exits that are used up by a hit before their turn. While $x$ and $y$ continue, the exits in $C_{r_i}(h)$ and $C_{r_j}(h)$ \emph{wait}.

There are at most $4\cdot2^R$ reveals at radius $R$, and altogether at most $P^{3/4}$ trees are visited for large $n$, since $2^R\le P^{1/2+4/21}$ for all these $R$. So each reveal is a hit with probability at most $2^{t+2}P^{-1/4}\le P^{-1/5}$, whatever happened before. Put $g_R=P^{-1/10}2^R$. The probability that more than $g_R$ of the reveals at radius $R$ are hits is at most
\[
 \left(\frac{\mathrm e\cdot4\cdot2^R\,P^{-1/5}}{g_R}\right)^{g_R}=\bigl(4\mathrm e\,P^{-1/10}\bigr)^{g_R},
\]
and $g_R\ge P^{1/15}$.

What do these hits cost? Consider a source and a radius $R'$ at which we need many of its exits. This is $R'\in I$ for $x$ and $y$, and $R'=h$ for the two gates. For the gates we only count hits before the waiting begins. A hit at radius $R$ uses up at most two exits that belong to the source. All smaller radii have been treated already, so these exits have some radius $r\ge R$. If $r>R'$, such an exit does not matter. If $r\le R'$, it would have led to at most $2^{R'-r}\le2^{R'-R}$ exits of radius $R'$, counting the exit itself when $r=R'$. So the hits cost the source at most
\[
 \sum_{R\le R'}2g_R\,2^{R'-R}\le2(R'+1)P^{-1/10}\,2^{R'}\le c_1\,2^{R'}
\]
exits of radius $R'$. By~\eqref{crowd}, at least $c_12^{R'}$ exits of $C_x(R')$ are really revealed for every $R'\in I$, and the same holds for $y$. Also, at least $c_12^h$ exits are in each waiting set when the waiting begins.

Each of the at most $P^{3/4}$ later reveals lands in a given waiting set with probability at most $2^{h+1}/P$. They use up more than half of the $c_12^h$ exits with probability at most
\[
 \left(\frac{\mathrm e\,P^{3/4}\,2^{h+1}/P}{c_12^{h-1}}\right)^{c_12^{h-1}}=\left(\frac{4\mathrm e}{c_1}\,P^{-1/4}\right)^{c_12^{h-1}}.
\]
Otherwise at least $c_12^{h-1}$ exits are available in this set at any time.

Both error probabilities are smaller than every fixed power of $1/n$. So with high probability all these bounds hold together, for all radii, all four roles and all choices of the sources. We call this the \emph{good case}.

\paragraph{Links.}
Let $R\in I$. Let $A_R$ be the set of pairs which are found when an exit in $C_x(R)$ is revealed and its partner lies in $C_{r_j}(h)$. Such a pair gives a walk from $x$ to $r_j$ with at most $R$ steps before the pair, one step across it, and at most $h$ steps after it. All other pairs on this walk led to new trees. Links are hits, so the walk crosses no other link. In the same way, $C_y(R)$ and $C_{r_i}(h)$ define $B_R$. Each pair is revealed only once, so these sets are disjoint.

It remains to bound $|A_R|$ from below. Consider the first $\lceil c_12^R\rceil$ reveals from $C_x(R)$. While at least $c_12^{h-1}$ exits of $C_{r_j}(h)$ are available, each reveal finds a link with probability at least $c_12^{h-1}/P$, whatever happened before. If fewer are available at some time, or if there are not enough reveals, stop and count all missing trials as successes. The number of successes is then at least as large, in distribution, as a binomial random variable of mean at least
\[
 c_12^R\cdot\frac{c_12^{h-1}}P=2\lambda_R,\qquad\text{where }c=c_1^2/4 .
\]
By Chernoff's bound it is smaller than $\lambda_R$ with probability at most $\exp(-\lambda_R/4)$. In the good case we never stop early, so all successes are links. Since $\lambda_R\ge c\,m^{1/3}\ge c(\log n)^2$, we have $\lambda_R\ge20\ln n$ for large $n$, and the error probability is at most $n^{-5}$. The same holds for $B_R$. By~\eqref{sizes} there are at most $P^4\le n^3$ choices of the sources, and $|I|\le\log n$.\hfill$\square$

\subsection{Matching the shifts}

Assume that the base has the property of Lemma~\ref{links}. For all $x,y,i,j$ choose the links and their walks. Read the walks for $B_R$ backwards, from $r_i$ to $y$. All this is done before we look at any shift. Now draw the shifts.

Fix $x,y,i,j$ and the sum $a+b$. Also fix the shifts of all pairs which are not links for this choice. The shift of a walk through a link is then a constant plus or minus the shift of the link. So it is uniformly distributed in $\Z_m$, and these shifts are independent for all links in all the sets $A_R$ and $B_R$.

\paragraph{Many different shifts.}
Put $u=\lceil\lambda_R\rceil$, and let $Z_R\subseteq\Z_m$ be the set of shifts of the walks through $u$ links in $A_R$. We claim that $|Z_R|\ge u/2$ except with probability at most $n^{-5}$. Otherwise at least half of the $u$ shifts repeat an earlier one. Each does so with probability at most $u/m$, whatever the earlier ones are. Since $u\le m^{2/3}$ and $u\ge20\ln n$, this has probability at most
\[
 2^u\left(\frac um\right)^{u/2}=\left(\frac{4u}m\right)^{u/2}\le\bigl(4m^{-1/3}\bigr)^{u/2}\le n^{-5}.
\]

\paragraph{A match gives a route.}
Let $S$ be an integer, to be chosen below, and let $W$ be the set of all $R\in I$ with $S-R\in I$. Suppose that for some $R\in W$ there are a shift $z\in Z_R$ and a link in $B_{S-R}$ whose walk from $r_i$ to $y$ has shift $z+a+b-1$. Then~\eqref{one} gives a route from $\state ixa$ to $\state jyb$ of length at most
\begin{equation}\label{length}
 1+(R+h+1)+(S-R+h+1)=S+2h+3 .
\end{equation}
Fix the sets $Z_R$, and suppose that each has at least $\lambda_R/2$ elements. Each link in $B_{S-R}$ gives such a match with probability at least $\lambda_R/(2m)$, independently of the others. There are at least $\lambda_{S-R}$ links in $B_{S-R}$. So there is no match at all with probability at most
\begin{equation}\label{fail}
 \prod_{R\in W}\left(1-\frac{\lambda_R}{2m}\right)^{\lambda_{S-R}}
 \le\exp\left(-\sum_{R\in W}\frac{\lambda_R\lambda_{S-R}}{2m}\right)
 =\exp\left(-\frac{c^2\,|W|\,2^{S+2h}}{2P^2m}\right).
\end{equation}

\paragraph{The choice of $S$.}
Let $C=2^{13}/c^2$, and let $S$ be the smallest integer with
\begin{equation}\label{choice}
 2^{S+2h}\ge\frac{C\,n(\log n)^2}{\log m}.
\end{equation}
We show that $|W|\ge\frac18\log m$ for large $n$. Write $2^{S+2h}=\rho P^2m$. By~\eqref{sizes} we have $1\le\rho\le C\log n$. The condition $S-R\in I$ means that $2^{R+h}$ lies between $\rho Pm^{1/3}$ and $\rho Pm^{2/3}$. So $W$ contains all integers $R$ with
\[
 \rho P\,m^{1/3}\le2^{R+h}\le P\,m^{2/3}.
\]
There are at least $\frac13\log m-\log\rho-1$ of these. Since $m\ge(\log n)^6$, we have $\log\rho\le\frac16\log m+O(1)$. This proves the claim.

By~\eqref{sizes} and~\eqref{choice}, the exponent in~\eqref{fail} is at least
\[
 \frac{c^2}2\cdot\frac{\log m}8\cdot\frac{C\,n(\log n)^2}{\log m}\cdot\frac1{128\,n\log n}=\frac{c^2C}{2^{11}}\log n=4\log n\ge4\ln n .
\]
So, including the cases in which some set $Z_R$ is too small, a match is missing with probability at most $n^{-4}+|I|\,n^{-5}\le2n^{-4}$. Whether there is a match depends only on $x,y,i,j$ and $a+b$. These can be chosen in at most $P^4m\le n^3$ ways for large $n$. Hence with high probability every two states are joined by a route of length at most $S+2h+3$. Since $S$ is minimal in~\eqref{choice},
\[
 \diam G\le S+2h+3\le\log\frac{2C\,n(\log n)^2}{\log m}+3
 =\log n+\log\log n+\log\frac{\log n}{\log m}+O(1).
\]
Here $c=2^{-30}$ and $C=2^{73}$, so the last term is at most $77$.

\subsection{Connectedness and the remaining claims}\label{finish}

Let $\Delta=S+2h+3$ be the bound just proved. We have shown more than we need for the diameter. With high probability, for every $x,y,i,j$ and every $s\in\Z_m$ there is a $z\in\Z_m$ for which $M$ has a walk from $x$ to $r_j$ with shift $z$ and a walk from $r_i$ to $y$ with shift $z+s$, of total length less than $\Delta$.

Take all four vertices equal to the same gate $r$. Reversing the first walk and then following the second gives a closed walk at $r$ with shift $s$, for every $s\in\Z_m$, of length less than $\Delta$. Now let $x$ and $y$ be arbitrary tree vertices and $z\in\Z_m$. Walk from $x$ to $r$ with some shift, and from $r$ to $y$ with some shift, each with fewer than $\Delta$ steps. Insert the closed walk at $r$ which corrects the total shift to $z$. This walk visits a gate and has length less than $3\Delta$. Therefore $M$ is connected and $d_*\le3\Delta$. Together with the estimate for loops and repeated edges in Section~\ref{construction}, this shows that a single draw passes the test with high probability. The proof of Theorem~\ref{diam} is complete.

\begin{proof}[Proof of Theorem~\ref{main}]
Given $N$, let $t$ be the smallest integer with $2^t\ge9\log N$, and put
\[
 m=2\lceil N^\delta/2\rceil,\qquad K=\left\lfloor\sqrt{\frac N{m(2^{t+1}-1)}}\right\rfloor,\qquad n=K^2m(2^{t+1}-1).
\]
Since $K\to\infty$, we have $n\le N$ and $n\ge N\bigl(1-\frac1{K+1}\bigr)^2=(1-o(1))N$. For large $N$ the conditions~\eqref{range} hold, and $\log n/\log m\to1/\delta$. So Theorem~\ref{diam} gives (b). Each draw of the map is accepted with probability $1-o(1)$, so the algorithm needs $1+o(1)$ draws on average. Proposition~\ref{cubic} and Theorem~\ref{distance} give (a). By~\eqref{bits} the rows at a vertex have $3|M|$ entries, where $|M|=O(n^{(1+\delta)/2}\sqrt{\log n})$, and each entry has $O(\log n)$ bits since $d_*<2|M|$. This proves (c). With high probability even $O(\log\log n)$ bits per entry are enough, because $d_*=O(\log n)$ by Theorem~\ref{diam}. Part (d) was shown in Section~\ref{routing}. The graph is determined by $K$, $t$, $m$ and the $P/2$ pairs with their shifts. Each pair takes $O(\log n)$ bits, and $P=O(\sqrt{n\log n/m})$ by~\eqref{sizes}. This and the searches of Section~\ref{memory} prove (e).
\end{proof}

\subsection{A certificate for a given graph}\label{certsec}

Theorem~\ref{diam} is asymptotic, and its proof applies only to astronomically large $n$. The distance formula and the router have no such restriction. They hold for every map that passes the test. For a given graph, the diameter can be bounded from the map alone.

\begin{proposition}\label{certificate}
Let $\rho$ be the smallest number such that for every tree vertex $x$ and every tree $j$, more than half of all $z\in\Z_m$ satisfy $d(x,r_j;z)\le\rho$. Then $\diam G\le2\rho+1$.
\end{proposition}
\begin{proof}
Consider~\eqref{one}. More than half of all $z$ make the first distance at most $\rho$. The second distance is $d(y,r_i;\,1-a-b-z)$, so it is also at most $\rho$ for more than half of all $z$. Some $z$ has both properties.
\end{proof}

One breadth-first search in $M$ from each gate $(r_j,0)$ gives all the distances that are needed. This takes $O(K|M|)=O(n)$ steps.

\section{Resilience to damage}\label{resilience}

Real networks lose edges and vertices. In this section we assume that the vertices keep their old tables, and ask how well the graph and its routing survive. We speak of broken edges. A lost vertex is the same as three broken edges.

\subsection{A detour for every edge}

\begin{proposition}\label{detour}
Under the assumptions of Theorem~\ref{diam}, the following holds with high probability. The two ends of every edge of $G$ are joined by a walk of length at most $8t+7$ that avoids this edge. So the loss of one edge increases no distance by more than $8t+6=O(\log\log n)$.
\end{proposition}
\begin{proof}
\emph{Two properties of the base.} For a tree vertex $v$, let $T_v$ consist of $v$ and everything below it. With high probability the base has the following properties.
\begin{enumerate}
\item[(i)] If $v$ is neither a root nor a leaf, some pair joins a leaf in $T_v$ to a leaf outside $T_v$.
\item[(ii)] For every tree $i$ there are trees $j\ne j'$, both different from $i$, such that some pair joins the left half of tree $i$ to tree $j$ and some pair joins the right half to tree $j'$.
\end{enumerate}
For (i), let $T_v$ have $q$ places, so $4\le q\le2^t$. They are all paired among themselves with probability
\[
 \frac{q-1}{P-1}\cdot\frac{q-3}{P-3}\cdots\frac1{P-q+1}\le\Bigl(\frac qP\Bigr)^{q/2}\le\Bigl(\frac{2^t}P\Bigr)^2=\frac1{4K^2}.
\]
There are fewer than $K2^{t+1}$ choices of $v$, and $2^t/K\to0$. If (ii) fails for tree $i$, then one of its halves has all its partners in tree $i$ and one other tree. To find the partners of the $2^t$ places in this half, we need at least $2^{t-1}$ reveals. Each of them lands in the two trees with probability at most $2^{t+2}/(P-2^{t+1})\le4/K$. So (ii) fails with probability at most $2K^2(4/K)^{2^{t-1}}\to0$. Since a single draw passes the test with high probability, both properties also hold for the accepted map with high probability.

From (ii) we get two walks of length $2t+1$ from the gate $r_i$ to other gates. Each descends through one half, crosses a pair and climbs to the root. They end at different gates and have no base edge in common. So for any given base edge we can choose one that avoids this edge, and for any given tree we can choose one that does not end there.

\emph{A walking edge.} Let $e$ join $\state iua$ to $\state iv{a+\sigma}$, and let $\varepsilon$ be the base edge behind it. In $M$ we choose walks $A$ from $(u,a)$ and $B$ from $(v,a+\sigma)$ to gates which avoid the edge between these two vertices. If $\varepsilon$ is a pair, both simply climb. If $\varepsilon$ is a tree edge, the walk from its upper end climbs. The walk from its lower end, say $v$, descends to a leaf from which a pair leaves $T_v$, crosses this pair and climbs. This is possible by (i). If $v$ is a leaf, any of its pairs will do. Should this pair join $v$ to itself, we return to $v$ in a different hour and climb there, across another copy of $\varepsilon$. In all cases $A$ and $B$ have at most $2t$ steps together. Let $Q$ be a walk of length $2t+1$ from $r_i$ to another gate which avoids $\varepsilon$. The detour is
\begin{center}
$A$,\enspace pass,\enspace $Q$,\enspace pass,\enspace $A$ backwards, $\varepsilon$, $B$,\enspace pass,\enspace $Q$ backwards,\enspace pass,\enspace $B$ backwards.
\end{center}
Altogether the token that was awake at the start makes the step $\varepsilon$, and the other one returns to $r_i$ with shift zero. By the proof of Theorem~\ref{distance}, the detour ends at $\state iv{a+\sigma}$. It never uses $e$. Indeed $A$ and $B$ at the two ends avoid it by choice, and $Q$ avoids $\varepsilon$. In the middle part the other token does not sleep on $r_i$. The length is at most $2\cdot2t+1+2(2t+1)+4=8t+7$.

\emph{A pass.} Let $e$ join $\state i{r_k}a$ to $\state k{r_i}{1-a}$. Let $U$ be a walk of length $2t+1$ from $r_k$ to a gate other than $r_k$ and $r_i$, and let $V$ be such a walk from $r_i$ to another gate. The detour is
\begin{center}
$U$,\enspace pass,\enspace $V$,\enspace pass,\enspace $U$ backwards,\enspace pass,\enspace $V$ backwards.
\end{center}
Both tokens return to their gates with shift zero, and the number of passes is odd. So the detour ends at $\state k{r_i}{1-a}$. In the first two passes one of the tokens is on the end of $U$. In the third pass the tokens are on $r_k$ and on the end of $V$, which is not $r_i$. So none of these is the pass $e$, where the tokens are on $r_i$ and $r_k$. The length is $4(2t+1)+3=8t+7$.
\end{proof}

These detours were found by GPT-6.3 Astra. They give a simple local rule. Every vertex stores one detour for each of its three edges, as a list of $O(t)$ ports. A message whose next edge is broken takes this list with it, follows the detour, and then continues on its old route as if it had crossed the edge. It fails only if an edge of its route and an edge of the detour for it are both broken. If edges break independently with probability $f$, this happens on a route of length $d$ with probability at most $d\,(8t+7)f^2$. So almost all messages arrive as long as $f=o\bigl((\log n\log\log n)^{-1/2}\bigr)$. Without detours, $f=o(1/\log n)$ is needed.

\subsection{Routing around any damage}

For heavier damage we can use the distance formula as a guide for a search.

\begin{proposition}\label{search}
Suppose that some edges of $G$ are broken, and that the vertex $u$ knows which. Then $u$ can find a shortest path in the damaged graph to every vertex that it can still reach. For this it needs only the map, its own three rows and the list of broken edges.
\end{proposition}
\begin{proof}
Search backwards from the destination with the A* algorithm~\cite{HNR}, and use the distance from $u$ in the undamaged graph as the guide. Theorem~\ref{distance} computes it from the rows of $u$. It is never larger than the distance in the damaged graph, and it changes by at most one along every edge. With such a guide, A* finds a shortest path.
\end{proof}

If nobody knows the damage, let the message carry a list of the broken edges that it has met. It starts on a shortest path. When its next edge is broken, the current vertex adds this edge to the list and plans a new path by Proposition~\ref{search}, as if only the edges on the list were broken. Every new plan is caused by an edge that was not on the list. So there are at most as many new plans as broken edges, and the message arrives whenever its destination can still be reached.

The following table shows a small experiment, run by Claude Opus~5.6. We drew five maps with $K=134$, $t=2$ and $m=8$ as in Section~\ref{construction}, so $n=1\,005\,536$, and broke each edge independently with probability $f$. The second and third columns give the average share of the vertices in the largest remaining piece, for SEBT2 and for five uniformly random simple cubic graphs of the same order. The other columns refer to $2000$ random pairs of vertices for each map. As the one detour we took a shortest one.
\begin{center}
\begin{tabular}{rccccc}
\hline
&\multicolumn{2}{c}{largest piece}&old route&arrived with&path length\\
$f$&SEBT2&random cubic&intact&one detour&with a list\\
\hline
1\%&100.0\%&100.0\%&81.4\%&97.4\%&1.06\\
5\%&99.99\%&99.99\%&35.6\%&61.6\%&1.35\\
10\%&99.9\%&99.9\%&12.6\%&22.4\%&1.91\\
\hline
\end{tabular}
\end{center}
With a list, all messages arrived whose destination could still be reached. These were $10\,000$, $9997$ and $9974$ of the $10\,000$ pairs. The last column gives the total length of their paths, divided by the total length of shortest paths in the damaged graph.

\subsection{Loss of whole copies, and a weak point}

The states with the sleeping token on a fixed gate form a copy of the map. Suppose that each copy is housed in one place, and that whole places are lost.

\begin{proposition}\label{copies}
Remove any set of copies from $G$, but not all of them. The remaining graph is connected, and Proposition~\ref{certificate} still bounds its diameter. Under the assumptions of Theorem~\ref{diam}, with high probability the bound of that theorem also remains valid, with the original $n$, for all choices of the removed copies at the same time.
\end{proposition}
\begin{proof}
A route with one pass walks in the copy of its source, passes, and walks in the copy of its destination. It uses no other copy. Any two states are joined by such a route, since $M$ is connected, and the two bounds were proved with such routes only.
\end{proof}

The weak point is the passes. They are only a fraction $1/\bigl(3(2^{t+1}-1)\bigr)$ of all edges, but they carry all traffic between different copies. Suppose for simplicity that $K$ is even, and divide the trees into two groups of equal size. Exactly $K^2m/4=n/\bigl(4(2^{t+1}-1)\bigr)$ passes join copies from different groups. So under the assumptions of Theorem~\ref{diam}, an attacker can split $G$ into two halves by breaking $O(n/\log n)$ chosen edges. In a random cubic graph this takes a constant fraction of all edges, with high probability~\cite{Bol88}. In short, SEBT2 withstood random damage as well as random cubic graphs did in our experiment, but it is more vulnerable to an attacker who knows the map.

\clearpage
\phantomsection

\bigskip
\noindent\textbf{Repository.}\enspace The author's research repository is at \url{https://github.com/EMHarp/Research}.
\end{document}